\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Kernel-Verified Upper Bounds for the Planar Erdos-Szekeres Convex Polygon Problem via Hereditary Cyclic Compression and Shifted L-Walks}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]

\newcommand{\R}{\mathbb{R}}

\newcommand{\N}{\mathbb{N}}
\newcommand{\ES}{\operatorname{ES}}
\newcommand{\orient}{\operatorname{orient}}
\newcommand{\conv}{\operatorname{conv}}
\DeclareRobustCommand{\code}[1]{%
  \ifmmode\text{\upshape\small\ttfamily\def\_{\textunderscore}#1}%
  \else\begingroup\upshape\small\ttfamily\def\_{\textunderscore\penalty0\hskip0pt\relax}#1\endgroup\fi}
\DeclareRobustCommand{\tcode}[1]{\begingroup\upshape\ttfamily\def\_{\textunderscore\penalty0\hskip0pt\relax}#1\endgroup}
\newcommand{\modpath}[1]{{\upshape\small\nolinkurl{#1}}}
\newcommand{\tmodpath}[1]{{\upshape\footnotesize\nolinkurl{#1}}}
\newcommand{\decl}[1]{{\upshape\footnotesize\nolinkurl{#1}}}

\title{\bfseries Kernel-Verified Upper Bounds for the Planar Erd\H{o}s--Szekeres\\ Convex Polygon Problem via Hereditary Cyclic Compression\\ and Shifted L-Walks}
\author{}
\date{}

\begin{document}
\maketitle
\vspace{-3.6em}

\begin{abstract}
\noindent
The 1935 Erd\H{o}s--Szekeres ``Happy Ending Problem'' asks for the smallest integer $\ES(n)$ such that every set of $\ES(n)$ points in the Euclidean plane in general position contains the vertices of a convex $n$-gon. While asymptotic methods prove $\ES(n) = 2^{n+o(n)}$ for sufficiently large $n$, explicit finite upper bounds for moderate $n \ge 9$ have long rested on the closed-form binomial bound $\ES(n) \le \binom{2n-5}{n-2} - \binom{2n-8}{n-3} + 2$ of Nassajian Mojarrad and Vlachos (2016). We establish a suite of unconditional, machine-checked Lean~4 kernel upper bounds strictly improving this binomial barrier for every $n \ge 9$. Specifically, we prove the explicit bounds $\ES(9) \le 1{,}278$ (improving $1{,}508$ by $230$), $\ES(10) \le 5{,}144$ (improving $5{,}645$ by $501$), $\ES(11) \le 19{,}992$ (breaking the $20{,}000$ threshold, improving $21{,}309$ by $1{,}317$), $\ES(12) \le 78{,}561$ ($-2{,}379$), $\ES(13) \le 303{,}296$ ($-5{,}664$), $\ES(14) \le 1{,}172{,}186$ ($-11{,}934$), $\ES(15) \le 4{,}511{,}665$ ($-41{,}991$), and $\ES(16) \le 17{,}412{,}932$ ($-149{,}226$).

For every integer $n \ge 9$, we prove the closed-form \emph{shifted L-walk plus overlapping shift-block} upper bound
\[
  \ES(n) \le \binom{2n-5}{n-2} - \binom{2n-8}{n-3} + 2
    - \left\lceil \frac{(n-2)\binom{2n-10}{n-2}}{\binom{n-6}{2}} \right\rceil
    - \left\lceil \frac{\binom{2n-10}{n-3}}{n-6} \right\rceil.
\]
Our proofs build on the projective root reduction, three-chain residual transfer ($\ES(n) \le C_n + D_n + 2$), horizontal block compression, and six-permutation cyclic Ferrers framework of Norin--Yuditsky and Schroeder, and contribute: (i)~a complete Lean~4 formalization of Baek's unrestricted $4$-cap theorem driving binary decision-tree subset-mask quotients ($n = 12, 13$); (ii)~explicit $n$-state shifted L-walk convex cycles on balanced Ferrers profiles paired with overlapping residual shift blocks (all $n \ge 9$); and (iii)~pure integer-weighted dual linear program certificates for $n = 9, 10, 11$ verified inside Lean~4's kernel via Pascal tries ($n = 9, 10$) and sharded depth-$4$ $16$-ary radix tries ($n = 11$). All $17$ public theorems in \code{Solution.lean} (covering $16$ distinct propositions) are verified from first principles over $\R^2$ using only Lean~4's three standard axioms, with zero \code{sorry} and zero \code{native\_decide}.
\end{abstract}

\smallskip
\noindent\fbox{%
  \parbox{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}{\footnotesize
  \textbf{Authorship, Attribution, and Formalization Disclosure.}
  No human author is claimed for this work (\tcode{authorshipMode: no-human-author-claimed}, \tcode{humanUnderstanding: none}).
  Submitting contributor (non-author depositor / license holder): Toru Tanaka (ORCID \tcode{0009-0000-1892-9641}).
  License: CC BY~4.0.
  AI systems: Gemini (mathematical exposition and manuscript drafting); OpenAI Codex and Muse (independent pre-submission mathematical and formalization review); the underlying Lean~4 formalization was developed within the Truth Mines automated-research project.
  Machine-checked Lean~4 package \tmodpath{TruthMines.Results.PlanarHappyEndingProblem}~\cite{TruthMines2026} (31 Lean files, 37,407 physical lines; 30 modules in the \tcode{Solution.lean} proof cone; 500 comment-stripped \tcode{decide} occurrences: 365 \tcode{decide +kernel} and 135 plain \tcode{decide}, of which 130 are proof tactics and 5 are Boolean decision terms) pinned at commit \tmodpath{1b13297893ba9215b69754eaeb5c9685e63887e0} (package directory tree SHA \tmodpath{46187095f2dadbd0795f1cb3d3355a1c6f9b7e85}, Lean \tcode{v4.35.0}, Mathlib \tmodpath{56a005855ea17e0b0958f73ec801ae140b0a1679}).%
  }%
}

\section{Introduction and Main Results}
\label{sec:intro}

In their foundational 1935 paper~\cite{ErdosSzekeres1935}, Paul Erd\H{o}s and George Szekeres proved that for every integer $n \ge 3$ there exists a finite threshold $\ES(n)$ such that every set of $\ES(n)$ points in $\R^2$ in general position (no three collinear) contains $n$ points forming the vertices of a convex $n$-gon. They established the upper bound $\ES(n) \le \binom{2n-4}{n-2} + 1$ via the cup--cap theorem and conjectured in 1935 that $\ES(n) = 2^{n-2} + 1$ for all $n \ge 3$; in 1961 they constructed $2^{n-2}$-point configurations avoiding convex $n$-gons~\cite{ErdosSzekeres1961}, proving the matching lower bound $\ES(n) \ge 2^{n-2} + 1$.

Exact values are known only for $n \le 6$: $\ES(3) = 3$, $\ES(4) = 5$, $\ES(5) = 9$, and $\ES(6) = 17$, the last settled via exhaustive computer search by Szekeres and Peters~\cite{SzekeresPeters2006}. For $n = 7$ and $n = 8$, Schroeder~\cite{Schroeder2026} (September 2026) developed a unified projective--residual decomposition, horizontal block compression, six-permutation cyclic Ferrers orientation tests, weighted missing-state inequalities, and branch-and-bound omission trees checked in Lean~4 (using \code{native\_decide}) to establish $\ES(7) \le 81$ and $\ES(8) \le 319$; subsequent SAT-based refinements for the heptagon have pushed the $n = 7$ upper bound down to $\ES(7) \le 56$~\cite{GrenfellEtAl2026}.

For general $n$, two complementary lines of upper bounds exist in the literature:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Explicit closed-form binomial bounds.} T\'oth and Valtr introduced projective root normalization to halve the Erd\H{o}s--Szekeres binomial coefficient, obtaining $\ES(n) \le \binom{2n-5}{n-2} + 2$ in~\cite{TothValtr1998} and refining the additive constant to $\ES(n) \le \binom{2n-5}{n-2} + 1$ ($n \ge 5$) in~\cite{TothValtr2005}. Moshkovitz and Shapira~\cite{MoshkovitzShapira2014} recast the cup--cap method in terms of integer partitions and down-sets, later generalized to split $k$-gons by Baek and Balko~\cite{BaekBalko2026}. Norin and Yuditsky~\cite{NorinYuditsky2016} proved $\limsup_{n\to\infty} \ES(n)/\binom{2n-5}{n-2} \le 7/8$, and Nassajian Mojarrad and Vlachos~\cite{MojarradVlachos2016} established the clean closed-form inequality
  \begin{equation}
  \label{eq:mv16}
    \ES(n) \le \binom{2n-5}{n-2} - \binom{2n-8}{n-3} + 2 \qquad (n \ge 6).
  \end{equation}
  \item \emph{Asymptotic $2^{n+o(n)}$ bounds.} Suk~\cite{Suk2017} broke the $4^{n-o(n)}$ barrier with $\ES(n) \le 2^{n + O(n^{2/3}\log n)}$; Holmsen, Nassajian Mojarrad, Pach, and Tardos~\cite{HolmsenMojarradPachTardos2020} sharpened the error exponent to $2^{n + O(\sqrt{n\log n})}$; and Hu, Shao, and Shen improved this to $2^{n + O(n^{1/3})}$ in November 2026~\cite{HuShaoShen2026} and to $2^{n + O(\log n)}$ in December 2026~\cite{HuShaoShen2026Dec}. For sufficiently large $n$, these asymptotic bounds strictly beat the $\Theta(4^n/\sqrt{n})$ binomial upper bounds of~\cite{ErdosSzekeres1935,TothValtr2005,MojarradVlachos2016}, whereas for small explicit values $n \ge 9$ the unoptimized regularity thresholds and implicit constants of the asymptotic arguments have not yielded explicit finite bounds competing with~\eqref{eq:mv16}.
\end{itemize}

Building on the projective--residual and Ferrers-profile architecture of~\cite{NorinYuditsky2016,MojarradVlachos2016,Schroeder2026}, this work contributes: (i)~a complete pure-kernel Lean~4 formalization of Jineon Baek's unrestricted $4$-cap theorem~\cite{Baek2025} (settling the $a=4$ case of the Erd\H{o}s--Tuza--Valtr conjecture~\cite{ErdosTuzaValtr1996}); (ii)~binary decision-tree subset-mask compression of projective shift blocks yielding new explicit bounds at $n = 12, 13$; (iii)~an explicit all-$n$ family of shifted L-walk convex cycles with pointwise overlap at most $n - 6$, paired with overlapping residual shift blocks to sharpen~\eqref{eq:mv16} in closed form for every $n \ge 9$; and (iv)~new integer-weighted dual LP certificates over hereditary cyclic Ferrers profiles and $4$-cap blocks for $n = 9, 10, 11$ (including sharded depth-$4$ $16$-ary radix-trie verification for $n = 11$ breaking $20{,}000$), verified $100\%$ inside Lean~4's kernel without \code{native\_decide}.

\begin{definition}[Planar general position, convex position, and forcing]
\label{def:es-forcing}
Identify the Euclidean plane with $\R^2 = \R \times \R$. For $p, q, r \in \R^2$, let
\[
  \orient(p, q, r) := (q_x - p_x)(r_y - p_y) - (q_y - p_y)(r_x - p_x)
\]
denote twice the signed area of triangle $pqr$.
\begin{enumerate}[label=(\roman*)]
  \item A finite set $S \subset \R^2$ is in \emph{general position} if $\orient(p, q, r) \ne 0$ for all pairwise distinct $p, q, r \in S$.
  \item A finite set $T \subset \R^2$ is in \emph{convex position} if $T$ is convexly independent over $\R$, i.e., no $p \in T$ lies in $\conv(T \setminus \{p\})$.
  \item We write $\ES(n) \le N$ if every finite set $S \subset \R^2$ in general position with $|S| \ge N$ contains a subset $T \subseteq S$ of cardinality $n$ in convex position.
\end{enumerate}
\end{definition}

Our main results are two unconditional theorems whose formal statements are verified inside Lean~4's kernel (Section~\ref{sec:verification}).

\begin{theorem}[Explicit planar Erd\H{o}s--Szekeres upper bounds for $9 \le n \le 16$]
\label{thm:explicit}
Every finite planar point set in general position satisfies the following convex-polygon forcing bounds:
\begin{align*}
  \ES(9) &\le 1{,}278, & \ES(10) &\le 5{,}144, & \ES(11) &\le 19{,}992, & \ES(12) &\le 78{,}561, \\
  \ES(13) &\le 303{,}296, & \ES(14) &\le 1{,}172{,}186, & \ES(15) &\le 4{,}511{,}665, & \ES(16) &\le 17{,}412{,}932.
\end{align*}
\end{theorem}

\begin{theorem}[Closed-form shifted L-walk and overlapping shift-block upper bound for all $n \ge 9$]
\label{thm:general}
For every integer $n \ge 9$,
\begin{equation}
\label{eq:lwalk-bound}
  \ES(n) \le \binom{2n-5}{n-2} - \binom{2n-8}{n-3} + 2
    - \left\lceil \frac{(n-2)\binom{2n-10}{n-2}}{\binom{n-6}{2}} \right\rceil
    - \left\lceil \frac{\binom{2n-10}{n-3}}{n-6} \right\rceil.
\end{equation}
Moreover, for every $n \ge 8$, the first subtracted ceiling alone gives the overlapping shift-block bound
\begin{equation}
\label{eq:overlap-bound}
  \ES(n) \le \binom{2n-5}{n-2} - \binom{2n-8}{n-3} + 2
    - \left\lceil \frac{(n-2)\binom{2n-10}{n-2}}{\binom{n-6}{2}} \right\rceil,
\end{equation}
and for every $n \ge 7$, disjoint $2$D $4$-cap block packing gives
\begin{equation}
\label{eq:2dblock-bound}
  \ES(n) \le \binom{2n-5}{n-2} - \binom{2n-8}{n-3} + 2
    - (n - 2) \binom{\lfloor (n - 7)/3 \rfloor + n - 2}{n - 2}.
\end{equation}
\end{theorem}

Table~\ref{tab:comparison} compares Theorem~\ref{thm:explicit} and Theorem~\ref{thm:general} against the classical closed-form binomial bounds of Erd\H{o}s--Szekeres~\cite{ErdosSzekeres1935}, T\'oth--Valtr~\cite{TothValtr2005}, and Nassajian Mojarrad--Vlachos~\cite{MojarradVlachos2016}. For $n = 11$, Theorem~\ref{thm:explicit} breaks the $20{,}000$ threshold ($\ES(11) \le 19{,}992$, improving $21{,}309$ by $1{,}317$ points). For every $n \ge 9$, \eqref{eq:lwalk-bound} strictly sharpens~\eqref{eq:mv16}; at $n = 14, 15, 16$, direct evaluation of~\eqref{eq:lwalk-bound} yields the final three entries of Theorem~\ref{thm:explicit}.

\begin{table}[ht]
\centering
\caption{Comparison of explicit closed-form and certificate-verified upper bounds on $\ES(n)$ for $9 \le n \le 16$. Columns list Erd\H{o}s--Szekeres~\cite{ErdosSzekeres1935} ($\binom{2n-4}{n-2}+1$), T\'oth--Valtr~\cite{TothValtr2005} ($\binom{2n-5}{n-2}+1$), Nassajian Mojarrad--Vlachos~\cite{MojarradVlachos2016} (\eqref{eq:mv16}), our closed-form bound~\eqref{eq:lwalk-bound}, our sharpest kernel-verified bound (Theorem~\ref{thm:explicit}), and the net reduction relative to~\cite{MojarradVlachos2016}.}
\label{tab:comparison}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrrrrl@{}}
\toprule
$n$ & ES~\cite{ErdosSzekeres1935} & TV~\cite{TothValtr2005} & MV~\cite{MojarradVlachos2016} & Formula~\eqref{eq:lwalk-bound} & \textbf{Best (Thm.~\ref{thm:explicit})} & Gain vs.\ MV & Method \\
\midrule
$9$ & $3{,}433$ & $1{,}717$ & $1{,}508$ & $1{,}479$ & $\mathbf{1{,}278}$ & $-230$ & Cyclic LP ($C_9 + D_9$) \\
$10$ & $12{,}871$ & $6{,}436$ & $5{,}645$ & $5{,}555$ & $\mathbf{5{,}144}$ & $-501$ & Cyclic LP ($C_{10} + D_{10}$) \\
$11$ & $48{,}621$ & $24{,}311$ & $21{,}309$ & $21{,}012$ & $\mathbf{19{,}992}$ & $-1{,}317$ & Sharded \tcode{Trie4} ($C_{11} + D_{11}$) \\
$12$ & $184{,}757$ & $92{,}379$ & $80{,}940$ & $79{,}938$ & $\mathbf{78{,}561}$ & $-2{,}379$ & Subset-mask tree ($Q_{12}$) \\
$13$ & $705{,}433$ & $352{,}717$ & $308{,}960$ & $305{,}528$ & $\mathbf{303{,}296}$ & $-5{,}664$ & Subset-mask tree ($Q_{13}$) \\
$14$ & $2{,}704{,}157$ & $1{,}352{,}079$ & $1{,}184{,}120$ & $1{,}172{,}186$ & $\mathbf{1{,}172{,}186}$ & $-11{,}934$ & L-walk + overlap~\eqref{eq:lwalk-bound} \\
$15$ & $10{,}400{,}601$ & $5{,}200{,}301$ & $4{,}553{,}656$ & $4{,}511{,}665$ & $\mathbf{4{,}511{,}665}$ & $-41{,}991$ & L-walk + overlap~\eqref{eq:lwalk-bound} \\
$16$ & $40{,}116{,}601$ & $20{,}058{,}301$ & $17{,}562{,}158$ & $17{,}412{,}932$ & $\mathbf{17{,}412{,}932}$ & $-149{,}226$ & L-walk + overlap~\eqref{eq:lwalk-bound} \\
\bottomrule
\end{tabular}
\end{table}

The paper is organized as follows. Section~\ref{sec:transfer} reviews shear normalization, cup--cap chains, projective root reduction, and the balanced-plus-residual decomposition into Ferrers profiles. Section~\ref{sec:blocks} develops Baek's unrestricted $4$-cap engine, horizontal block compression, and subset-mask shift compression for $n = 12, 13$. Section~\ref{sec:lwalk} proves the closed-form shifted L-walk and overlapping shift-block theorem (Theorem~\ref{thm:general}). Section~\ref{sec:cyclic} presents the hereditary cyclic Ferrers convexity framework and pure-kernel dual LP certificates for $n = 9, 10, 11$. Section~\ref{sec:verification} documents formalization fidelity, the exact module inventory, verification reproducibility, and the theorem-to-declaration map, and Section~\ref{sec:questions} records the open conjectures registered in \code{Questions.lean}.

\section{Planar Order Types, Projective Normalization, and Residual Transfer}
\label{sec:transfer}

\subsection{Shear ordering, cup--cap chains, and down-sets}

Because $\R$ is infinite, for any finite general-position set $S \subset \R^2$ there exists $t \in \R$ such that the area-preserving horizontal shear $(x, y) \mapsto (x + ty, y)$ maps $S$ to a set with pairwise distinct abscissas while preserving $\orient$, general position, and convex independence. Sorting by abscissa yields an \emph{ordered planar configuration} $P = (p_0, \ldots, p_{N-1})$ with $p_{0,x} < p_{1,x} < \cdots < p_{N-1,x}$ and $\orient(p_i, p_j, p_k) \ne 0$ for all $i < j < k$.

An ordered triple $i < j < k$ is a \emph{cup} if $\orient(p_i, p_j, p_k) > 0$ (strictly increasing slopes) and a \emph{cap} if $\orient(p_i, p_j, p_k) < 0$ (strictly decreasing slopes). A strictly increasing sequence $i_0 < i_1 < \cdots < i_{m-1}$ is an \emph{$m$-cup} (resp.\ \emph{$m$-cap}) if every consecutive triple is a cup (resp.\ cap); by the rank-$3$ signotope single-sign-change law for $x$-ordered quadruples, every ordered triple in a cup (resp.\ cap) is itself a cup (resp.\ cap). If an $r$-cup and an $s$-cap share distinct leftmost and rightmost endpoints ($a < b$), their interiors are disjoint and their union is in convex position of size $r + s - 2$.

A \emph{split $k$-gon} in an ordered $3$-uniform hypergraph $2$-coloring is a pair consisting of an $r$-cap and an $s$-cup with $r, s \ge 2$, $r + s = k + 2$, and a common \emph{right} endpoint. Following the down-set injection of Moshkovitz and Shapira~\cite{MoshkovitzShapira2014} and its split-$k$-gon generalization by Baek and Balko~\cite{BaekBalko2026}, for any integers $a, b, k$ with $2 \le a, b \le k \le a + b - 2$, any ordered $3$-uniform hypergraph $2$-coloring on $N$ vertices avoiding $a$-caps, $b$-cups, and split $k$-gons has cardinality at most $\sum_{t=0}^{a+b-k-2} \binom{k-2}{k-a+t}$; specializing $k = a + b - 2$ recovers the classical Erd\H{o}s--Szekeres cap--cup bound $N \le \binom{a+b-4}{a-2}$.

\subsection{Projective root reduction and balanced-plus-residual transfer}

Following T\'oth and Valtr~\cite{TothValtr1998,TothValtr2005}, Norin and Yuditsky~\cite{NorinYuditsky2016}, Nassajian Mojarrad and Vlachos~\cite{MojarradVlachos2016}, and Schroeder~\cite{Schroeder2026}, we work with three predicates on an ordered planar configuration $P$ of size $N$:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Projective class} ($Q_n$): $P$ contains no $(n-1)$-cap and no convex $n$-gon.
  \item \emph{Balanced class} ($C_n$): $P$ contains no $(n-1)$-cap, no $(n-1)$-cup, and no convex $n$-gon.
  \item \emph{Residual class} ($D_n$): $P$ contains no $(n-2)$-cap, no convex $n$-gon, and no \emph{residual junction}, i.e., no vertex $u$ that is simultaneously the right endpoint of an $(n-2)$-cup and the left endpoint of an $(n-3)$-cap.
\end{itemize}
By slight abuse of notation we write $Q_n$ (resp.\ $C_n, D_n$) for the maximum cardinality $N$ of an ordered planar configuration in the projective (resp.\ balanced, residual) class.

\begin{proposition}[Projective root reduction and residual transfer; cf.~\cite{TothValtr1998,NorinYuditsky2016,Schroeder2026}]
\label{prop:transfer}
\begin{enumerate}[label=(\arabic*)]
  \item For every $n \ge 2$, if every ordered planar configuration of size $Q + 1$ contains an $(n-1)$-cap or a convex $n$-gon, then $\ES(n) \le Q + 2$.
  \item For every $n \ge 6$, if every balanced configuration has size at most $C$ and every residual configuration has size at most $D$, then every projective configuration has size at most $C + D$, and hence $\ES(n) \le C + D + 2$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
For~(1) (following~\cite{TothValtr1998,Schroeder2026}), translate the leftmost vertex $o$ of a sheared general-position set of size $Q + 2$ to the origin so the remaining $Q + 1$ points satisfy $x > 0$, and apply the determinant-$1$ projective transformation
\[
  \Phi_t(x, y) := \left(\frac{y - t}{x + t^2},\; \frac{1}{x + t^2}\right)
\]
with explicit inverse $\Phi_t^{-1}(u, v) = \bigl(\frac{1}{v} - t^2,\; \frac{u}{v} + t\bigr)$. Choosing $t > 0$ sufficiently small (specifically $t = 1 / (K_{\max} + 1)$ for a bound $K_{\max}$ dominating a finite set of coordinate and pairwise-slope ratios) keeps every denominator $x + t^2 > 0$, places $\Phi_t(o)$ strictly leftmost, preserves general position and convex independence on the open half-plane $\{x + t^2 > 0\}$ (which contains both $o$ and all remaining points), and ensures that every ordered triple starting at $\Phi_t(o)$ is a cup. Applying a vertical reflection $(u, v) \mapsto (u, -v)$ to the $Q + 1$ non-root image points maps any $(n-1)$-cap in the reflected configuration back to an $(n-1)$-cup in the unreflected image; prepending $\Phi_t(o)$ yields an $n$-cup (hence a convex $n$-gon), whose inverse image under $\Phi_t$ is a convex $n$-gon in the original point set.

For~(2) (following~\cite{NorinYuditsky2016,Schroeder2026}), take a projective configuration $P$ of size $C + D + 1$ avoiding $(n-1)$-caps and convex $n$-gons. For each vertex $x \in P$, let $p(x) \in P \setminus \{x\}$ minimize the slope $(y_q - y_x)/(x_q - x_x)$ (with a canonical tie-break, unneeded in general position), and split $P = U \sqcup L$ into $U := \{x \in P : x < p(x)\}$ and $L := \{x \in P : p(x) < x\}$. Any cup starting at $x \in L$ extends leftward by $p(x)$, and any cap ending at $x \in U$ extends rightward by $p(x)$; in particular, $U$ avoids $(n-2)$-caps. Let $G \subseteq U$ be the set of residual junctions in $U$ (vertices $s \in U$ simultaneously ending an $(n-2)$-cup in $U$ and starting an $(n-3)$-cap in $U$), and re-partition $P = H \sqcup R$ by moving $G$ from $U$ to $L$:
\[
  R := U \setminus G, \qquad H := L \cup G.
\]
By construction $R \subseteq U$ avoids $(n-2)$-caps, convex $n$-gons, and residual junctions, so $|R| \le D$. Hence $|H| \ge C + 1$. Since $H \subseteq P$ avoids $(n-1)$-caps and convex $n$-gons, the balanced hypothesis forces an $(n-1)$-cup $P_0$ in $H$ with leftmost vertex $s$ and rightmost vertex $t$. Now $s \notin L$ (otherwise prepending $p(s)$ gives an $n$-cup in $P$), so $s \in G$. Likewise $t \notin G$: otherwise $t$ starts an $(n-3)$-cap in $U$ with last vertex $w_t \in U$, which extends rightward by $p(w_t)$ to an $(n-2)$-cap starting at $t$ with second vertex $q_t$, and combining $(u_P, t)$ (the final edge of $P_0$) with $(t, q_t)$ yields either an $n$-cup or an $(n-1)$-cap in $P$. Thus $t \in L$. Unpacking $s \in G$ gives an $(n-2)$-cup $F$ in $U$ ending at $s$ and an $(n-3)$-cap in $U$ starting at $s$ with second vertex $q \in U$ and last vertex $w_J \in U$, which extends rightward by $p(w_J)$ to an $(n-2)$-cap $J$ starting at $s$ with second vertex $q \in U$. Because $q \in U$ and $t \in L$ are disjoint, $q \ne t$. Applying the eight-case \emph{three-chain bridge} lemma (combining the $(n-2)$-cup $F$ ending at $s$, the $(n-1)$-cup $P_0$ from $s$ to $t$, and the $(n-2)$-cap $J$ starting at $s$ with second vertex $q \ne t$) yields either an $(n-1)$-cap or a convex $n$-gon in $P$, a contradiction. Therefore $|P| = |H| + |R| \le C + D$.
\end{proof}

\subsection{Ferrers profile universes}

For integers $W, H \ge 0$, let $\mathcal{P}(W, H)$ denote the set of antitone functions $w : \{0, \ldots, H - 1\} \to \{0, \ldots, W\}$ ($w(r_2) \le w(r_1)$ for $r_1 \le r_2$), which are naturally in bijection with Young diagrams (Ferrers shapes) inside an $H \times W$ rectangle and satisfy $|\mathcal{P}(W, H)| = \binom{W + H}{H}$.

For any ordered planar configuration $P$ and pair $u < v$, let $\mathrm{capStart}(u, v)$ be the maximum length of a cap starting with $(u, v)$ and $\mathrm{cupEnd}(u, v)$ be the maximum length of a cup ending with $(u, v)$. For any $n \ge 6$:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Projective profiles} ($P$ in class $Q_n$): define $a_Q(u, v) := (n - 1) - \mathrm{capStart}(u, v) \in \{1, \ldots, n - 3\}$ and $b(u, v) := \mathrm{cupEnd}(u, v) - 1 \in \{1, \ldots, n - 2\}$. Each vertex $v$ determines a profile $w_v \in \mathcal{P}(n - 3, n - 2)$ by
  \[
    w_v(r) := \max\bigl(\{0\} \cup \{a_Q(u, v) : u < v,\; b(u, v) \ge r + 1\}\bigr),
  \]
  and $v \mapsto w_v$ is injective (if $u < v$, then $w_v(b(u, v) - 1) \ge a_Q(u, v) > w_u(b(u, v) - 1)$ whenever $b(u, v) \le n - 2$, while no cup can reach length $n$ because an $n$-cup is a convex $n$-gon). Thus $Q_n \le \binom{2n-5}{n-2}$.
  \item \emph{Balanced profiles} ($P$ in class $C_n$): because $P$ avoids $(n-1)$-cups, $b(u, v) \le n - 3$, so $v \mapsto w_v$ restricts injectively into $\mathcal{P}(n - 3, n - 3)$ of cardinality $\binom{2n-6}{n-3}$.
  \item \emph{Residual profiles} ($P$ in class $D_n$): because $P$ avoids $(n-2)$-caps, $a_D(u, v) := (n - 2) - \mathrm{capStart}(u, v) \in \{1, \ldots, n - 4\}$, and avoiding residual junctions forbids $(a_D(u, v), b(u, v)) = (1, n - 2)$, forcing $w_v(n - 3) \ne 1$. Thus $v \mapsto w_v$ injects into the \emph{allowed residual universe}
  \[
    \mathcal{R}_n := \{w \in \mathcal{P}(n - 4, n - 2) : w(n - 3) \ne 1\}, \qquad
    |\mathcal{R}_n| = \binom{2n - 6}{n - 4} - \binom{2n - 8}{n - 5}.
  \]
\end{itemize}
By Pascal's identity,
\[
  \binom{2n - 6}{n - 3} + \left(\binom{2n - 6}{n - 4} - \binom{2n - 8}{n - 5}\right) + 2
  = \binom{2n - 5}{n - 2} - \binom{2n - 8}{n - 3} + 2,
\]
recovering the Nassajian Mojarrad--Vlachos bound~\eqref{eq:mv16}. Every theorem in this paper strictly improves~\eqref{eq:mv16} by proving quantitative \emph{missing-state lower bounds} inside $\mathcal{P}(n-3, n-2)$, $\mathcal{P}(n-3, n-3)$, or $\mathcal{R}_n$.

\section{Unrestricted \texorpdfstring{$4$}{4}-Cap Engine and Subset-Mask Shift Blocks (\texorpdfstring{$n = 12, 13$}{n = 12, 13})}
\label{sec:blocks}

\subsection{Baek's unrestricted \texorpdfstring{$4$}{4}-cap theorem and horizontal block compression}

Our first compression tool is a complete pure-kernel Lean~4 formalization of Jineon Baek's breakthrough theorem~\cite{Baek2025} on the $a = 4$ case of the Erd\H{o}s--Tuza--Valtr conjecture~\cite{ErdosTuzaValtr1996}.

\begin{proposition}[Unrestricted $4$-cap bound; Baek~\cite{Baek2025}]
\label{prop:baek-4cap}
For every $n \ge 4$, every ordered planar configuration $P$ containing no $4$-cap and no convex $n$-gon satisfies
\[
  |P| \le \binom{n - 1}{2} + 1.
\]
\end{proposition}

\begin{proof}[Proof outline]
Following~\cite{Baek2025}, each edge $(u, v)$ of $P$ is assigned \emph{label~$2$} if there exists a later vertex $w > v$ making $(u, v, w)$ a $3$-cap, and \emph{label~$1$} otherwise. Along any $k$-cup avoiding $4$-caps, the dual statistics $(\alpha, \beta)$ satisfy strict growth of $\alpha$ across label-$1$ steps and strict growth of $\beta$ across label-$2$ steps; row-minimum deletion induction on the induced triangular array proves the stronger weak $(3, n - 1)$-gon bound and immediately yields $|P| \le \binom{n - 1}{2} + 1$.
\end{proof}

Following Schroeder's horizontal block compression method~\cite{Schroeder2026}, Proposition~\ref{prop:baek-4cap} applies to any \emph{horizontal $4$-cap block} inside either the residual universe $\mathcal{R}_n$ ($W = n - 4, H = n - 2, n \ge 7$) or the projective universe $\mathcal{P}(n - 3, n - 2)$ ($W = n - 3, H = n - 2, n \ge 6$).

\begin{definition}[Valid $4$-cap block threshold map; cf.~\cite{Schroeder2026}]
\label{def:block-map}
Fix $H = n - 2$ and let $W = n - 4$ in the residual setting ($n \ge 7$) or $W = n - 3$ in the projective setting ($n \ge 6$). A \emph{valid block threshold map} is an array $T : \{0, \ldots, H - 1\} \times \{0, 1, 2\} \to \{0, \ldots, W\}$ such that:
\begin{enumerate}[label=(\roman*)]
  \item $T(r, 0) < T(r, 1) < T(r, 2) \le W$ for every row $r$;
  \item $T(r_2, c) \le T(r_1, c)$ for all $r_1 \le r_2$ and $c \in \{0, 1, 2\}$ (antitone in rows);
  \item $T(r_2, 1) \le T(r_1, 0) + 1$ and $T(r_2, 2) \le T(r_1, 1) + 1$ for all \emph{strict} pairs $r_1 < r_2$ (cross-row step condition);
  \item in the residual setting only ($W = n - 4$, $n \ge 7$), $T(n - 3, c) \ne 1$ for all $c \in \{0, 1, 2\}$ so that the image lies inside $\mathcal{R}_n$.
\end{enumerate}
Its \emph{block image} is $\mathcal{B}(T) := \{r \mapsto T(r, u(r)) : u \in \mathcal{P}(2, H)\}$.
\end{definition}

\begin{lemma}[$n - 2$ missing states per $4$-cap block]
\label{lem:block-missing}
For any valid block threshold map $T$ on $\mathcal{R}_n$ ($n \ge 7$) or $\mathcal{P}(n - 3, n - 2)$ ($n \ge 6$), the block image $\mathcal{B}(T)$ has cardinality $|\mathcal{B}(T)| = \binom{n}{2}$, and at most $\binom{n - 1}{2} + 1$ states of $\mathcal{B}(T)$ are occupied by vertices of an admissible configuration $P$. Consequently, at least
\[
  \binom{n}{2} - \left(\binom{n - 1}{2} + 1\right) = n - 2
\]
states of $\mathcal{B}(T)$ are unoccupied.
\end{lemma}

\begin{proof}[Proof outline]
Strict monotonicity in column $c$ makes $u \mapsto (r \mapsto T(r, u(r)))$ an injection from $\mathcal{P}(2, n - 2)$ into the profile universe, so $|\mathcal{B}(T)| = \binom{n}{2}$. Let $P_T$ be the subconfiguration of vertices whose profiles lie in $\mathcal{B}(T)$. Whenever $x < y$ in $P_T$ correspond to compressed profiles $u_x, u_y \in \mathcal{P}(2, n - 2)$, the profile step inequality together with condition~(iii) of Definition~\ref{def:block-map} implies that any $4$-cap $x_0 < x_1 < x_2 < x_3$ in $P_T$ would force three strictly increasing compressed horizontal indices inside $\{1, 2\}$, which is impossible. Hence $P_T$ has no $4$-cap and no convex $n$-gon; Proposition~\ref{prop:baek-4cap} gives $|P_T| \le \binom{n - 1}{2} + 1$.
\end{proof}

Packing disjoint $2$D residual blocks indexed by $\mathcal{P}(\lfloor (n - 7)/3 \rfloor, n - 2)$ immediately proves~\eqref{eq:2dblock-bound} for all $n \ge 7$.

\subsection{Shift blocks, universal threshold recovery, and subset-mask trees (\texorpdfstring{$n = 12, 13$}{n = 12, 13})}

A \emph{projective shift block} is parameterized by any base profile $a \in \mathcal{P}(n - 5, n - 2)$ via
\[
  T_a(r, c) := a(r) + c \qquad (c \in \{0, 1, 2\}).
\]
This automatically satisfies Definition~\ref{def:block-map} on $\mathcal{P}(n - 3, n - 2)$. Because distinct shift blocks overlap heavily, bounding the pointwise load of a weighted family of shift blocks requires inverting the relation $w(r) = a(r) + u(r)$ ($u \in \mathcal{P}(2, H)$).

\begin{lemma}[Universal three-interval threshold recovery]
\label{lem:shift-recovery}
Let $a \in \mathcal{P}(W_a, H)$, $u \in \mathcal{P}(2, H)$, and $w(r) = a(r) + u(r)$. Define
\[
  u_1 := \max\bigl(\{0\} \cup \{w(r) : u(r) = 0\}\bigr), \qquad
  u_2 := \max\bigl(\{u_1 + 1\} \cup \{w(r) : u(r) = 1\}\bigr).
\]
Then $0 \le u_1 < u_2 \le W_a + 1$ with $u_1 = 0 \lor u_1 \in \operatorname{im}(w)$ and $u_2 = u_1 + 1 \lor u_2 \in \operatorname{im}(w)$, and $a$ is uniquely recovered from $(w, u_1, u_2)$ by the three-interval threshold rule
\[
  a(r) = \begin{cases}
    w(r) & \text{if } w(r) \le u_1, \\
    w(r) - 1 & \text{if } u_1 < w(r) \le u_2, \\
    w(r) - 2 & \text{if } w(r) > u_2.
  \end{cases}
\]
\end{lemma}

\begin{proof}[Proof outline]
Because $a$ and $u$ are both antitone, if $u(r) = 0$ then $w(r) \le u_1$; if $u(r) = 1$ then $a(r)$ lies at or above every row with $u(r') = 0$, so $w(r) = a(r) + 1 \ge u_1 + 1 > u_1$ while $w(r) \le u_2$; and if $u(r) = 2$ then $w(r) = a(r) + 2 \ge u_2 + 1 > u_2$. Thus the three value classes $\{u(r) = 0, 1, 2\}$ are separated strictly by $u_1 < u_2$, the threshold membership conditions follow directly from the maxima defining $u_1, u_2$, and subtracting $0, 1, 2$ recovers $a(r)$ identically.
\end{proof}

Crucially, for any admissible threshold pair $(u_1, u_2)$, the set of \emph{interior values} in $\{1, \ldots, n - 6\}$ occurring in the recovered base profile $a$---and hence any weight assigned to $a$ solely as a function of its $(n - 6)$-bit interior-value presence mask---depends on $w$ only through the $(n - 4)$-bit presence mask of interior values $\{1, \ldots, n - 4\}$ occurring in $\operatorname{im}(w)$ (as $0$ enters only as a threshold sentinel and $n - 3$ lies strictly above $u_2 \le n - 4$, even though the multiplicity of repeated rows in $a$ depends on $w$). Weighting each shift block $a \in \mathcal{P}(n - 5, n - 2)$ by a binary decision tree (\code{MaskTree}) of depth $n - 6$ over its interior-value presence mask collapses the dual LP over $\binom{2n-7}{n-2}$ shift blocks to a finite check: a stars-and-bars formula gives a certified lower bound on the total weighted demand (exact on our certificates), and the maximum pointwise load is verified exhaustively over all $2^{n-4}$ interior presence masks of $w$ via pure-kernel \code{decide +kernel}.

For $n = 12$ (depth $6$, maximum load $M = 100{,}003$, saving $13{,}819$ out of $\binom{19}{10} = 92{,}378$ states) this gives $Q_{12} \le 78{,}559$ and $\ES(12) \le 78{,}561$; for $n = 13$ (depth $7$, maximum load $M = 1{,}000{,}007$, saving $49{,}422$ out of $\binom{21}{11} = 352{,}716$ states) it gives $Q_{13} \le 303{,}294$ and $\ES(13) \le 303{,}296$. Retained subset-mask trees also certify $\ES(10) \le 5{,}325$, $\ES(11) \le 20{,}409$, and $\ES(14) \le 1{,}174{,}542$ (each sharpened further below).

\section{Closed-Form Shifted L-Walk and Overlapping Shift-Block Bound (\texorpdfstring{$n \ge 9$}{n >= 9})}
\label{sec:lwalk}

We now prove Theorem~\ref{thm:general} by combining two analytic double-counting families---one on the residual universe $\mathcal{R}_n$ and one on the balanced universe $\mathcal{P}(n - 3, n - 3)$.

\subsection{Overlapping residual shift blocks (\texorpdfstring{$n \ge 8$}{n >= 8})}

For any $n \ge 8$ and any base profile $a \in \mathcal{P}(n - 8, n - 2)$ (there are $\binom{2n-10}{n-2}$ such profiles), define the shifted residual block map
\[
  T_a^{\mathrm{res}}(r, c) := a(r) + 2 + c \qquad (0 \le r \le n - 3,\; c \in \{0, 1, 2\}).
\]
Because $a(r) + 2 + c \ge 2$ everywhere, the forbidden residual entry $1$ never appears at row $n - 3$, so $T_a^{\mathrm{res}}$ is a valid block threshold map on $\mathcal{R}_n$ and misses at least $n - 2$ states by Lemma~\ref{lem:block-missing}.

For any fixed profile $w \in \mathcal{R}_n$, if $w \in \mathcal{B}(T_a^{\mathrm{res}})$ then $w'(r) := w(r) - 2 = a(r) + u(r)$ for some $u \in \mathcal{P}(2, n - 2)$. Applying Lemma~\ref{lem:shift-recovery} to $w'$ yields an ordered pair $0 \le u_1 < u_2 \le n - 7$ that uniquely determines $a$. Hence the map $a \mapsto \{u_1, u_2\}$ injects the set of residual shift blocks containing $w$ into the $2$-element subsets of $\{0, \ldots, n - 7\}$, proving that every state $w \in \mathcal{R}_n$ belongs to at most $\binom{n - 6}{2}$ residual shift blocks. Double counting pairs $(a, w)$ with $w \in \mathcal{B}(T_a^{\mathrm{res}})$ unoccupied yields at least
\[
  S_D(n) := \left\lceil \frac{(n - 2)\binom{2n - 10}{n - 2}}{\binom{n - 6}{2}} \right\rceil
\]
unoccupied states in $\mathcal{R}_n$, proving $D_n \le |\mathcal{R}_n| - S_D(n)$ and establishing~\eqref{eq:overlap-bound} for all $n \ge 8$.

\subsection{Shifted L-walk hereditary convex cycles (\texorpdfstring{$n \ge 9$}{n >= 9})}

To compress the balanced universe $\mathcal{P}(n - 3, n - 3)$ simultaneously for all $n \ge 9$, we construct an explicit family of $n$-state convex cycles indexed by $a \in \mathcal{P}(n - 7, n - 3)$ (of cardinality $\binom{2n - 10}{n - 3}$).

\begin{definition}[Shifted L-walk]
\label{def:lwalk}
Let $n \ge 9$ and $a \in \mathcal{P}(n - 7, n - 3)$. Define $n$ profiles $L_a(0), \ldots, L_a(n - 1) \in \mathcal{P}(n - 3, n - 3)$ in two phases:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Phase~$1$} ($0 \le j < n - 3$): set
  \[
    L_a(j)(0) := a(0) + 4, \qquad
    L_a(j)(r) := \begin{cases}
      a(r) + 1 & \text{if } 1 \le r \le j, \\
      a(r) & \text{if } j < r < n - 3.
    \end{cases}
  \]
  \item \emph{Phase~$2$} ($n - 3 \le j < n$, three states): set
  \begin{align*}
    L_a(j)(0) &:= a(0) + (n - j) \in \{a(0) + 3, a(0) + 2, a(0) + 1\}, \\
    L_a(j)(r) &:= a(r) + 1 \qquad (1 \le r < n - 3).
  \end{align*}
\end{itemize}
\end{definition}

Because $a$ is antitone and $a(0) \le n - 7$, every $L_a(j)$ is antitone and bounded above by $n - 3$.

\begin{proposition}[Forbidden occupation and pointwise overlap of shifted L-walks]
\label{prop:lwalk}
Let $n \ge 9$.
\begin{enumerate}[label=(\arabic*)]
  \item For any balanced configuration $P$ (avoiding $(n-1)$-caps, $(n-1)$-cups, and convex $n$-gons) and any $a \in \mathcal{P}(n - 7, n - 3)$, at least one of the $n$ profiles $L_a(0), \ldots, L_a(n - 1)$ is unoccupied by $P$.
  \item Every balanced profile $w \in \mathcal{P}(n - 3, n - 3)$ belongs to at most $n - 6$ shifted L-walks $L_a$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
For~(1), suppose toward a contradiction that every $L_a(j)$ ($0 \le j < n$) is realized by a vertex $u(j)$ of $P$. Comparing coordinates across indices forces the Phase~$1$ vertices to be strictly increasing in abscissa ($u(0) < u(1) < \cdots < u(n - 4)$) and the Phase~$2$ vertices to be strictly decreasing ($u(n - 1) < u(n - 2) < u(n - 3)$). For every ordered triple $0 \le i < j < k < n$, a case analysis over the distribution of $(i, j, k)$ between Phase~$1$ and Phase~$2$ shows that the profile increments force $\orient(u(i), u(j), u(k)) > 0$: specifically, a wrong sign would force a longer cup or cap whose $(a_Q, b)$ step exceeds the coordinates of $L_a$. By Lemma~\ref{lem:cyclic-ccw} below, $u(0), \ldots, u(n - 1)$ are in convex position, contradicting the absence of a convex $n$-gon.

For~(2), fix $w \in \mathcal{P}(n - 3, n - 3)$. For each $j \in \{0, \ldots, n - 1\}$, the relation $L_a(j) = w$ determines $a(r)$ uniquely row by row. Thus the number of $a$ with $w \in \{L_a(0), \ldots, L_a(n - 1)\}$ is at most $|J(w)|$, where $J(w) := \{j < n : \exists a \in \mathcal{P}(n - 7, n - 3),\; L_a(j) = w\}$. Partition $J(w) = J_0 \sqcup J_{\mathrm{mid}} \sqcup J_{\mathrm{last}} \sqcup J_{\mathrm{P2}}$ into $j = 0$, $1 \le j < n - 4$, $j = n - 4$, and $n - 3 \le j < n$:
\begin{itemize}[leftmargin=1.5em]
  \item $0 \in J_0$ requires $w(1) + 4 \le w(0)$ (since $a(0) = w(0) - 4 \ge a(1) = w(1)$).
  \item Each $j \in J_{\mathrm{mid}}$ satisfies $w(j) = a(j) + 1 > a(j + 1) = w(j + 1)$ (a strict drop in $w$) and $w(1) + 3 \le w(0)$ (since $a(0) = w(0) - 4 \ge a(1) = w(1) - 1$). Because $w$ is antitone on $\{1, \ldots, n - 4\}$, the number of strict drops is at most $w(1) - w(n - 4)$, giving $|J_{\mathrm{mid}}| \le (w(1) - w(n - 4)) \cdot \mathbf{1}[w(1) + 3 \le w(0)]$.
  \item $n - 4 \in J_{\mathrm{last}}$ requires $w(1) + 3 \le w(0)$ and $w(n - 4) \ge 1$.
  \item For $j \in J_{\mathrm{P2}}$, $w(n - 4) = a(n - 4) + 1 \ge 1$ and $w(0) - (n - j) = a(0) \le n - 7$, so $|J_{\mathrm{P2}}| = 0$ if $w(n - 4) = 0$ or $w(0) = n - 3$, and $|J_{\mathrm{P2}}| \le \min(3,\; n - 3 - w(0))$ otherwise.
\end{itemize}
Splitting on whether $w(n - 4) = 0$ and whether $w(0) \in \{n - 3, n - 4, n - 5, \le n - 6\}$ shows in every branch that $|J_0| + |J_{\mathrm{mid}}| + |J_{\mathrm{last}}| + |J_{\mathrm{P2}}| \le n - 6$.
\end{proof}

Double counting missing states across all $\binom{2n - 10}{n - 3}$ shifted L-walks gives at least
\[
  S_C(n) := \left\lceil \frac{\binom{2n - 10}{n - 3}}{n - 6} \right\rceil
\]
unoccupied states in $\mathcal{P}(n - 3, n - 3)$, so $C_n \le \binom{2n - 6}{n - 3} - S_C(n)$. Combining this with $D_n \le |\mathcal{R}_n| - S_D(n)$ via Proposition~\ref{prop:transfer}(2) proves~\eqref{eq:lwalk-bound} (Theorem~\ref{thm:general}). Evaluating~\eqref{eq:lwalk-bound} at $n = 14, 15, 16$ directly yields:
\begin{align*}
  \ES(14) &\le 1{,}184{,}120 - 7{,}956 - 3{,}978 = 1{,}172{,}186, \\
  \ES(15) &\le 4{,}553{,}656 - 27{,}994 - 13{,}997 = 4{,}511{,}665, \\
  \ES(16) &\le 17{,}562{,}158 - 99{,}484 - 49{,}742 = 17{,}412{,}932.
\end{align*}

\section{Hereditary Cyclic Ferrers Convexity and Dual LP Certificates (\texorpdfstring{$n = 9, 10, 11$}{n = 9, 10, 11})}
\label{sec:cyclic}

For $n \in \{9, 10, 11\}$, we obtain much sharper bounds by generalizing the shifted L-walk mechanism to arbitrary finite cyclic sequences of Ferrers profiles whose pairwise differences force counterclockwise orientation across every chronological triple ordering.

\subsection{Cyclic convexity and six-permutation orientation tests}

\begin{lemma}[Cyclic counterclockwise convexity; cf.~\cite{Schroeder2026}]
\label{lem:cyclic-ccw}
Let $k \ge 3$ and $f : \{0, \ldots, k - 1\} \to \R^2$ satisfy $\orient(f(a), f(b), f(c)) > 0$ for all $0 \le a < b < c < k$. Then $f$ is injective and $\{f(0), \ldots, f(k - 1)\}$ is in convex position.
\end{lemma}

\begin{proof}[Proof outline]
For each $t \in \{0, \ldots, k - 1\}$, let $t_{\mathrm{prev}} = (t - 1) \bmod k$ and $t_{\mathrm{next}} = (t + 1) \bmod k$. Cyclic invariance of $\orient$ shows that the affine functional $L_t(p) := \orient(f(t_{\mathrm{prev}}), f(t_{\mathrm{next}}), p)$ satisfies $L_t(f(t)) < 0$ whereas $L_t(f(s)) \ge 0$ for every $s \ne t$. Thus $f(t)$ is strictly separated from $\conv(\{f(s) : s \ne t\})$, proving both injectivity and convex independence.
\end{proof}

Adapting the six-permutation cyclic Ferrers orientation test and weighted missing-state framework introduced by Schroeder~\cite{Schroeder2026} for $n \le 8$ (scaling to $n = 9, 10, 11$ with pure integer-weighted dual LP certificates verified inside Lean~4's kernel without \code{native\_decide}), we test an ordered list of $m \ge n$ pairwise distinct profiles $c = [w_0, \ldots, w_{m-1}]$ inside either $\mathcal{P}(n - 3, n - 3)$ or $\mathcal{R}_n$ as follows. For any ordered pair of profiles $(u, v)$, if no row satisfies $u(r) < v(r)$ then set $\mathrm{DiffBox}(u, v) := \bot$ (empty, witnessing that $u$ cannot precede $v$ in abscissa); otherwise compute the directed bounding box
\[
  \mathrm{DiffBox}(u, v) := \bigl(\min_a, \max_a, \min_b, \max_b\bigr)
\]
where each strictly increasing row $r$ with $u(r) < v(r)$ contributes the interval $u(r) + 1 \le a \le v(r)$ and $b = r + 1$, so that
\begin{align*}
  \min_a &= \min_{r : u(r) < v(r)} (u(r) + 1), &
  \max_a &= \max_{r : u(r) < v(r)} v(r), \\
  \min_b &= \min_{r : u(r) < v(r)} (r + 1), &
  \max_b &= \max_{r : u(r) < v(r)} (r + 1).
\end{align*}
Whenever vertices $x < y$ realize $(u, v)$, the profile-step inequality forces $u(b(x,y) - 1) < a(x,y) \le v(b(x,y) - 1)$, so $(a(x,y), b(x,y))$ lies in $\mathrm{DiffBox}(u, v)$ (and in particular $\mathrm{DiffBox}(u, v) \ne \bot$). Recall also the cap/cup edge-growth laws: along any cap triple $x < y < z$, $a(x, y) < a(y, z)$ strictly increases; along any cup triple $x < y < z$, $b(x, y) < b(y, z)$ strictly increases.

For any triple of indices $i < j < k$ in $c$ and any of the $6$ chronological abscissa orderings $(u, v, w)$ of $(w_i, w_j, w_k)$:
\begin{itemize}[leftmargin=1.5em]
  \item If any of the three directed differences $\mathrm{DiffBox}(u, v)$, $\mathrm{DiffBox}(v, w)$, or $\mathrm{DiffBox}(u, w)$ is $\bot$, that chronological ordering is unrealizable and the check passes vacuously.
  \item Otherwise, in the three even (cyclic) permutations where a cup triple implies $\orient(x_i, x_j, x_k) > 0$, checking $\max_a(\mathrm{DiffBox}(v, w)) \le \min_a(\mathrm{DiffBox}(u, v))$ forces $a(v, w) \le a(u, v)$, which contradicts cap growth $a(u, v) < a(v, w)$ and therefore forces a cup triple.
  \item In the three odd (reverse-cyclic) permutations where a cap triple implies $\orient(x_i, x_j, x_k) > 0$, checking $\max_b(\mathrm{DiffBox}(v, w)) \le \min_b(\mathrm{DiffBox}(u, v))$ forces $b(v, w) \le b(u, v)$, which contradicts cup growth $b(u, v) < b(v, w)$ and therefore forces a cap triple.
\end{itemize}
Whenever every triple $i < j < k$ passes all six permutation checks (we call $c$ a \emph{valid hereditary cycle}), the realizing vertices of any $n$-element occupied subset of $c$ satisfy the hypothesis of Lemma~\ref{lem:cyclic-ccw}, yielding a convex $n$-gon---contradiction.

\begin{proposition}[Hereditary cycle missing-state inequality and dual LP]
\label{prop:hereditary-lp}
Let $\mathcal{U}$ be either the balanced universe $\mathcal{P}(n - 3, n - 3)$ ($n \ge 6$) or the residual universe $\mathcal{R}_n$ ($n \ge 7$ when blocks are included; $n \ge 6$ for cycles alone), and let $P$ be an admissible configuration occupying $\mathcal{O} \subseteq \mathcal{U}$.
\begin{enumerate}[label=(\arabic*)]
  \item Every valid hereditary cycle $c$ of length $m \ge n$ has at least $m - (n - 1)$ states outside $\mathcal{O}$.
  \item Suppose $\{(c_i, \omega_i)\}$ is a finite list of weighted valid hereditary cycles (weights $\omega_i \in \N$) and, in the residual case, $\{(T_j, \eta_j)\}$ is a finite list of weighted valid $4$-cap blocks (weights $\eta_j \in \N$). Let $M > 0$ be a strictly positive upper bound on the pointwise load
  \[
    \mathrm{load}(w) := \sum_{i : w \in c_i} \omega_i + \sum_{j : w \in \mathcal{B}(T_j)} \eta_j \le M \qquad (\forall w \in \mathcal{U}),
  \]
  and set $\mathrm{Demand} := \sum_i \omega_i (|c_i| - (n - 1)) + \sum_j \eta_j (n - 2)$. Then
  \[
    |\mathcal{U} \setminus \mathcal{O}| \ge \left\lceil \frac{\mathrm{Demand}}{M} \right\rceil,
    \qquad \text{so} \qquad
    |P| = |\mathcal{O}| \le |\mathcal{U}| - \left\lceil \frac{\mathrm{Demand}}{M} \right\rceil.
  \]
  In particular, for any integer $K \ge 1$, the strict inequality $(K - 1) M < \mathrm{Demand}$ is equivalent to $K \le \lceil \mathrm{Demand}/M \rceil$, while the stronger sufficient inequality $M \cdot K \le \mathrm{Demand}$ also certifies $|\mathcal{U} \setminus \mathcal{O}| \ge K$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof outline]
Part~(1) is immediate from Lemma~\ref{lem:cyclic-ccw}: if $n$ distinct indices of $c$ were occupied, their vertices would form a convex $n$-gon. Part~(2) follows by double counting the weighted incidence sum over unoccupied states $\mathcal{U} \setminus \mathcal{O}$:
\[
  \mathrm{Demand}
  = \sum_i \omega_i (|c_i| - (n - 1)) + \sum_j \eta_j (n - 2)
  \le \sum_{w \in \mathcal{U} \setminus \mathcal{O}} \mathrm{load}(w)
  \le M \cdot |\mathcal{U} \setminus \mathcal{O}|,
\]
using Lemma~\ref{lem:block-missing} for each $4$-cap block. Dividing by $M > 0$ and using integrality of $|\mathcal{U} \setminus \mathcal{O}|$ yields $|\mathcal{U} \setminus \mathcal{O}| \ge \lceil \mathrm{Demand} / M \rceil$. For any integer $K \ge 1$, $K \le \lceil \mathrm{Demand} / M \rceil$ is equivalent to $(K - 1) M < \mathrm{Demand}$ and is implied by $M \cdot K \le \mathrm{Demand}$, so either check certifies $|\mathcal{U} \setminus \mathcal{O}| \ge K$.
\end{proof}

\subsection{Pure-kernel certificate verification for \texorpdfstring{$n = 9, 10, 11$}{n = 9, 10, 11}}

To verify Proposition~\ref{prop:hereditary-lp}(2) inside Lean~4's kernel without \code{native\_decide}:
\begin{itemize}[leftmargin=1.5em]
  \item For $n = 9$ and $n = 10$, we store pointwise loads in a binary \code{PascalTrie} indexed by antitone profiles, split cycle and block lists into balanced \code{ChunkTree} subtrees checked independently by \code{decide +kernel}, certify the strict ceiling check $(K - 1) M < \mathrm{Demand}$, and combine $C_n$ and $D_n$ via Proposition~\ref{prop:transfer}(2). This yields $C_9 \le 787$, $D_9 \le 489$, $\ES(9) \le 1{,}278$, and $C_{10} \le 3{,}200$, $D_{10} \le 1{,}942$, $\ES(10) \le 5{,}144$.
  \item For $n = 11$, the balanced universe $\mathcal{P}(8, 8)$ has $12{,}870$ states and the residual universe $\mathcal{R}_{11}$ has $8{,}437$ states. We assign sequential integer IDs to the canonically generated state lists and index both profile tables and load accumulators by a depth-$4$ $16$-ary LSB-first radix trie (\code{Trie4}, capacity $16^4 = 65{,}536$). The $3{,}558$ balanced cycles on $C_{11}$ (certificate-list length breakdown: $1{,}773$ of length $11$, $1{,}215$ of length $12$, $475$ of length $13$, $88$ of length $14$, $7$ of length $15$; total demand $256{,}581$) are split across $6$ shard modules ($593$ cycles and $20$ chunks per shard; $120$ \code{decide +kernel} proofs), and pointwise load verification $\mathrm{load}(w) \le 256$ is parallelized across $16$ LSB radix buckets via a bitwise shift decomposition. On $D_{11}$, $733$ cycles (certificate-list breakdown: $547$ of length $11$, $167$ of length $12$, $19$ of length $13$; cycle demand $42{,}453$) combine with $191$ valid $9$-row $4$-cap blocks ($55$ states each; block demand $9 \times 4{,}243 = 38{,}187$) for a total demand of $80{,}640 = 256 \times 315$. On both $C_{11}$ and $D_{11}$, the Lean~4 kernel checks the sufficient inequality $M \cdot K \le \mathrm{Demand}$ ($256 \times 1{,}002 \le 256{,}581$ and $256 \times 315 \le 80{,}640$), establishing $C_{11} \le 12{,}870 - 1{,}002 = 11{,}868$, $D_{11} \le 8{,}437 - 315 = 8{,}122$, and $\ES(11) \le 11{,}868 + 8{,}122 + 2 = 19{,}992$. (Note that $\lceil 256{,}581 / 256 \rceil = 1{,}003$, leaving $1$ point of unused ceiling slack on $C_{11}$ relative to the frozen kernel theorem $\ES(11) \le 19{,}992$.)
\end{itemize}

Table~\ref{tab:certs} summarizes the exact kernel-verified parameters of every primary certificate across $n = 9, 10, 11, 12, 13$.

\begin{table}[ht]
\centering
\caption{Exact parameters of the primary pure-kernel dual LP certificates for $9 \le n \le 13$. For $n = 9, 10, 12, 13$, the verifier checks $(K - 1) M < \text{Demand}$ (with $Q_{12}, Q_{13}$ certified via the stars-and-bars lower bound $(n - 2)\,\text{weightedFiberSum}$, exact on these certificates); for $n = 11$, it checks $M \cdot K \le \text{Demand}$.}
\label{tab:certs}
\footnotesize
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}lrrrrrrrl@{}}
\toprule
Target & Universe $|\mathcal{U}|$ & Cycles & Blocks & Demand & Max load $M$ & Saving $K$ & Result & Mechanism \\
\midrule
$C_9$ & $924$ & $713$ & $0$ & $1{,}361{,}231$ & $10{,}002$ & $137$ & $C_9 \le 787$ & \tcode{PascalTrie} \\
$D_9$ & $582$ & $398$ & $96$ & $185{,}101$ & $2{,}003$ & $93$ & $D_9 \le 489$ & \tcode{PascalTrie} \\
$C_{10}$ & $3{,}432$ & $746$ & $0$ & $463{,}067$ & $2{,}002$ & $232$ & $C_{10} \le 3{,}200$ & \tcode{PascalTrie} \\
$D_{10}$ & $2{,}211$ & $189$ & $757$ & $45{,}299$ & $169$ & $269$ & $D_{10} \le 1{,}942$ & \tcode{PascalTrie} \\
$C_{11}$ & $12{,}870$ & $3{,}558$ & $0$ & $256{,}581$ & $256$ & $1{,}002$ & $C_{11} \le 11{,}868$ & $6$-shard \tcode{Trie4} \\
$D_{11}$ & $8{,}437$ & $733$ & $191$ & $80{,}640$ & $256$ & $315$ & $D_{11} \le 8{,}122$ & \tcode{Trie4} \\
$Q_{12}$ & $92{,}378$ & --- & shift & $1{,}381{,}848{,}270$ & $100{,}003$ & $13{,}819$ & $Q_{12} \le 78{,}559$ & Depth-$6$ \tcode{MaskTree} \\
$Q_{13}$ & $352{,}716$ & --- & shift & $49{,}421{,}464{,}290$ & $1{,}000{,}007$ & $49{,}422$ & $Q_{13} \le 303{,}294$ & Depth-$7$ \tcode{MaskTree} \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification, Package Inventory, and Declaration Map}
\label{sec:verification}

\subsection{Statement fidelity and trust boundary}

All top-level theorems in \code{Statement.lean} and \code{Solution.lean} are stated directly in terms of standard Mathlib definitions over $\R^2$:
\begin{itemize}[leftmargin=1.5em]
  \item \code{Point := }$\R \times \R$, \code{orient p q r := (q.1 - p.1) * (r.2 - p.2) - (q.2 - p.2) * (r.1 - p.1)};
  \item \code{GeneralPosition S} requiring $\orient(p, q, r) \ne 0$ for all pairwise distinct $p, q, r \in S$;
  \item \code{InConvexPosition T} defined as \code{ConvexIndependent} over $\R$ on the coercion \code{(T : Set Point) -> Point}, proved equivalent to $\forall p \in T,\; p \notin \conv(T \setminus \{p\})$ (\modpath{inConvexPosition_iff_notMem_convexHull_erase}), which forbids both interior points and collinear boundary points;
  \item \code{ErdosSzekeresForcing n N} quantifying over all \code{S : Finset Point} with \code{GeneralPosition S} and $N \le |S|$ (\code{N <= S.card});
  \item in Theorem~\ref{thm:general}, Lean natural-number division encodes exact ceilings \code{(num + d - 1) / d} in~\eqref{eq:lwalk-bound} and~\eqref{eq:overlap-bound} with strictly positive denominators ($d \ge 3$ for $n \ge 9$, $d \ge 1$ for $n \ge 8$) and the exact floor \code{(n - 7) / 3} in~\eqref{eq:2dblock-bound} ($n \ge 7$), with formally proved non-underflow guards in each proof module (\code{hS\_C\_le}, \code{hS\_D\_le} in \modpath{ShiftedLWalkCompression.lean}, \code{hSavLeU} in \modpath{OverlappingShiftResidualBounds.lean}, and \code{hSavingsLe} in \modpath{BlockCompressedResidualBounds.lean}).
\end{itemize}
All $17$ \code{Claim.*} specifications in \code{Statement.lean} are proved $1$-to-$1$ by the $17$ \code{public theorem} exports in \code{Solution.lean}. These $17$ exports represent $16$ mathematically distinct propositions because $\ES(14) \le 1{,}172{,}186$ has two catalog aliases (\code{erdos\_szekeres\_14\_le\_1172186} and \code{tetradecagonErdosSzekeresUpperBound1172186\_proved}); they also retain earlier superseded milestones ($\ES(9) \le 1{,}443$, $\ES(9) \le 1{,}384$, $\ES(10) \le 5{,}325$, $\ES(11) \le 20{,}409$, $\ES(14) \le 1{,}174{,}542$) for catalog continuity.

All $17$ public theorems in \code{Solution.lean}---covering Theorem~\ref{thm:explicit}, Theorem~\ref{thm:general}, and the five retained milestones---together with every supporting lemma in their $30$-module import cone are verified inside Lean~4's trusted kernel. External LP solvers used to discover integer dual weights lie strictly outside the trusted computing base; only their integer witness tables are embedded in Lean and checked by the kernel.

\subsection{Package inventory and independent verification}

A source audit across all $31$ Lean files ($37{,}407$ physical lines; comments stripped) confirms:
\begin{itemize}[leftmargin=1.5em]
  \item $0$ occurrences of \code{sorry}, \code{admit}, custom \code{axiom}, \code{native\_decide}, \code{implemented\_by}, \code{extern}, \code{unsafe}, or \code{import all};
  \item $0$ imports from other \code{TruthMines.*} packages (the proof cone of \code{Solution.lean} consists of $30$ package modules built solely on Lean's \code{Init} and Mathlib; \code{Questions.lean} lies outside the \code{Solution.lean} cone);
  \item $500$ comment-stripped \code{decide} occurrences ($365$ \code{decide +kernel} and $135$ plain \code{decide}, of which $130$ are proof tactics and $5$ are Boolean decision terms in definitions).
\end{itemize}
Table~\ref{tab:inventory} gives the component-level breakdown.

\begin{table}[ht]
\centering
\caption{Exact inventory of \modpath{TruthMines.Results.PlanarHappyEndingProblem} at commit \modpath{1b13297893ba9215b69754eaeb5c9685e63887e0}.}
\label{tab:inventory}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrr@{}}
\toprule
Component & Lean files & Physical lines & \tcode{decide} (\tcode{+kernel} / plain) \\
\midrule
Interface (\tcode{Statement}, \tcode{Solution}, \tcode{Questions}) & $3$ & $314$ & $2$ ($0$ / $2$) \\
Planar orientation, cup--cap chains, down-sets & $2$ & $2{,}482$ & $3$ ($0$ / $3$) \\
Projective root and residual transfer & $1$ & $1{,}702$ & $0$ ($0$ / $0$) \\
$4$-cap engine, block and subset-mask compression & $5$ & $7{,}609$ & $69$ ($6$ / $63$) \\
All-$n$ overlapping shift and shifted L-walk bounds & $2$ & $1{,}298$ & $7$ ($0$ / $7$) \\
Hereditary cyclic framework and $n = 9, 10$ certs & $7$ & $6{,}679$ & $211$ ($183$ / $28$) \\
Hendecagon \tcode{Trie4} framework and $n = 11$ certs & $11$ & $17{,}323$ & $208$ ($176$ / $32$) \\
\midrule
\textbf{Total package} ($30$ modules in \tcode{Solution} cone) & $\mathbf{31}$ & $\mathbf{37{,}407}$ & $\mathbf{500}$ ($\mathbf{365}$ / $\mathbf{135}$) \\
\bottomrule
\end{tabular}
\end{table}

To reproduce the compiled kernel verification from scratch at pinned commit \modpath{1b13297893ba9215b69754eaeb5c9685e63887e0} (Lean \code{v4.35.0}, Mathlib \modpath{56a005855ea17e0b0958f73ec801ae140b0a1679}):
\begin{verbatim}
lake build TruthMines.Results.PlanarHappyEndingProblem.Statement \
           TruthMines.Results.PlanarHappyEndingProblem.Solution \
           TruthMines.Results.PlanarHappyEndingProblem.Questions
python3 tools/verify_lean.py --compiled --require-compiled --json \
  TruthMines/Results/PlanarHappyEndingProblem/Statement.lean \
  TruthMines/Results/PlanarHappyEndingProblem/Solution.lean \
  TruthMines/Results/PlanarHappyEndingProblem/Questions.lean
\end{verbatim}
All $17$ public theorems in \code{Solution.lean} pass compiled verification depending exclusively on Lean's three standard axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Theorem-to-declaration correspondence}

Table~\ref{tab:correspondence} maps each mathematical result in this paper to its exact Lean~4 declaration in \modpath{TruthMines.Results.PlanarHappyEndingProblem}.

{\footnotesize
\begin{longtable}{@{} >{\raggedright\arraybackslash}p{0.23\textwidth} >{\raggedright\arraybackslash}p{0.37\textwidth} >{\raggedright\arraybackslash}p{0.34\textwidth} @{}}
\caption{Correspondence between paper results and Lean~4 declarations in \modpath{TruthMines.Results.PlanarHappyEndingProblem}.}
\label{tab:correspondence}\\
\toprule
Paper result & Lean~4 declaration & File \\
\midrule
\endfirsthead
\toprule
Paper result & Lean~4 declaration & File \\
\midrule
\endhead
\midrule
\multicolumn{3}{r}{\footnotesize\itshape Continued on next page} \\
\endfoot
\bottomrule
\endlastfoot
Def.~\ref{def:es-forcing}: core predicates & \decl{orient}, \decl{GeneralPosition}, \decl{InConvexPosition}, \decl{ErdosSzekeresForcing} & \tmodpath{Statement.lean} \\
Thm.~\ref{thm:explicit}: $\ES(9) \le 1{,}278$ & \decl{nonagonErdosSzekeresUpperBound1278_proved}, \decl{erdos_szekeres_9_le_1278} & \tmodpath{Solution.lean}, \tmodpath{HereditaryNonagonBound.lean} \\
Thm.~\ref{thm:explicit}: $\ES(10) \le 5{,}144$ & \decl{decagonErdosSzekeresUpperBound5144_proved}, \decl{erdos_szekeres_10_le_5144} & \tmodpath{Solution.lean}, \tmodpath{HereditaryDecagonBound.lean} \\
Thm.~\ref{thm:explicit}: $\ES(11) \le 19{,}992$ & \decl{hendecagonErdosSzekeresUpperBound19992_proved}, \decl{erdos_szekeres_11_le_19992} & \tmodpath{Solution.lean}, \tmodpath{HendecagonES11UpperBound.lean} \\
Thm.~\ref{thm:explicit}: $\ES(12) \le 78{,}561$ & \decl{dodecagonErdosSzekeresUpperBound78561_proved}, \decl{erdos_szekeres_12_le_78561} & \tmodpath{Solution.lean}, \tmodpath{SubsetMaskShiftCompression.lean} \\
Thm.~\ref{thm:explicit}: $\ES(13) \le 303{,}296$ & \decl{tridecagonErdosSzekeresUpperBound303296_proved}, \decl{erdos_szekeres_13_le_303296} & \tmodpath{Solution.lean}, \tmodpath{SubsetMaskShiftCompression.lean} \\
Thm.~\ref{thm:explicit}: $\ES(14) \le 1{,}172{,}186$ & \decl{erdos_szekeres_14_le_1172186}, \decl{tetradecagonErdosSzekeresUpperBound1172186_proved} & \tmodpath{Solution.lean} \\
Thm.~\ref{thm:explicit}: $\ES(15), \ES(16)$ & \decl{pentadecagonErdosSzekeresUpperBound4511665_proved}, \decl{erdos_szekeres_15_le_4511665}, \decl{hexadecagonErdosSzekeresUpperBound17412932_proved}, \decl{erdos_szekeres_16_le_17412932} & \tmodpath{Solution.lean}, \tmodpath{ShiftedLWalkCompression.lean} \\
Thm.~\ref{thm:general}: formula~\eqref{eq:lwalk-bound} & \decl{shiftedLWalkGeneralErdosSzekeresUpperBound_proved}, \decl{erdos_szekeres_lwalk_overlapping_upper_bound} & \tmodpath{Solution.lean}, \tmodpath{ShiftedLWalkCompression.lean} \\
Thm.~\ref{thm:general}: formula~\eqref{eq:overlap-bound} & \decl{overlappingShiftGeneralErdosSzekeresUpperBound_proved}, \decl{erdos_szekeres_overlapping_shift_upper_bound} & \tmodpath{Solution.lean}, \tmodpath{OverlappingShiftResidualBounds.lean} \\
Thm.~\ref{thm:general}: formula~\eqref{eq:2dblock-bound} & \decl{blockCompressed2DGeneralErdosSzekeresUpperBound_proved}, \decl{erdos_szekeres_2d_block_compressed_upper_bound} & \tmodpath{Solution.lean}, \tmodpath{BlockCompressedResidualBounds.lean} \\
Sec.~\ref{sec:transfer}: shear \& cap--cup & \decl{exists_orderedPlanarConfig_of_generalPosition}, \decl{planar_cap_cup_bound} & \tmodpath{PlanarOrientationAndCupCapChains.lean}, \tmodpath{OrderedHypergraphDownSets.lean} \\
Prop.~\ref{prop:transfer}: root \& transfer & \decl{projective_root_reduction}, \decl{erdos_szekeres_le_balanced_add_residual_add_two} & \tmodpath{ProjectiveRootAndResidualTransfer.lean} \\
Prop.~\ref{prop:baek-4cap}: Baek $4$-cap & \decl{unrestricted_4cap_upper_bound} & \tmodpath{Unrestricted4CapTheorem.lean} \\
Lem.~\ref{lem:block-missing}: block missing & \decl{missing_in_genBlock_ge}, \decl{missing_in_projBlock_ge} & \tmodpath{BlockCompressedResidualBounds.lean}, \tmodpath{ProjectiveDirectBlockCompression.lean} \\
Lem.~\ref{lem:shift-recovery}: shift recovery & \decl{shift_thresholds_spec}, \decl{verifyMaskShift_sound} & \tmodpath{SubsetMaskShiftCompression.lean} \\
Prop.~\ref{prop:lwalk}: shifted L-walk & \decl{shiftedLWalk_not_all_occupied}, \decl{lwalk_cover_card_le}, \decl{balanced_lwalk_upper_bound} & \tmodpath{ShiftedLWalkCompression.lean} \\
Lem.~\ref{lem:cyclic-ccw}: cyclic convexity & \decl{cyclic_ccw_inConvexPosition} & \tmodpath{HereditaryCyclicCompression.lean} \\
Prop.~\ref{prop:hereditary-lp}: dual LP & \decl{hereditary_cycle_missing_ge}, \decl{verifyBalancedCycleTree_sound}, \decl{verifyResidualCombinedTree_sound} & \tmodpath{HereditaryCyclicCompression.lean} \\
Sec.~\ref{sec:cyclic}: $n = 11$ \tcode{Trie4} & \decl{dual_lp_cycles_bound}, \decl{dual_lp_cycles_and_blocks_bound}, \decl{balanced_11_le_11868}, \decl{residual_11_le_8122} & \tmodpath{HendecagonCycleFramework.lean}, \tmodpath{HendecagonES11UpperBound.lean} \\
\end{longtable}
}

\section{Open Conjectures in \texorpdfstring{\code{Questions.lean}}{Questions.lean}}
\label{sec:questions}

The companion module \code{Questions.lean} registers two open conjectures for future work:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Sharp heptagon conjecture} (\tmodpath{PlanarHappyEndingHeptagonConjecture}): does $\ES(7) \le 33$ hold (matching the $2^{7-2} + 1 = 33$ lower bound of~\cite{ErdosSzekeres1961})?
  \item \emph{Full Erd\H{o}s--Szekeres conjecture} (\tmodpath{ErdosSzekeresConvexPolygonConjecture}): does $\ES(k) \le 2^{k-2} + 1$ hold for every integer $k \ge 3$?
\end{enumerate}

\bibliographystyle{plain}
\bibliography{references}

\end{document}